\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1.1in]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{hyperref}
\hypersetup{
  colorlinks,  linkcolor={red!50!black},  citecolor={blue!50!black},  urlcolor={blue!75!black},
  pdftitle={Lowest terms of Kac polynomials and the BPS Lie algebra of a quiver}, pdfauthor={Jiarui Fei}
}

\newtheorem{theorem}{Theorem}[section]
\renewcommand{\thetheorem}{\ifnum\value{section}>0 \thesection.\fi\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\val}{\operatorname{val}_q}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Logpl}{\operatorname{Log}_{\mathrm{pl}}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\bnu}{\boldsymbol\nu}
\newcommand{\bmu}{\boldsymbol\mu}
\newcommand{\bla}{\boldsymbol\lambda}
\newcommand{\KK}{\mathcal K}
\newcommand{\TT}{\mathcal T}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\CC}{\mathcal C}

\numberwithin{equation}{section}
\allowdisplaybreaks

\begin{document}
\title[Lowest terms of Kac polynomials]{Lowest Terms of Kac Polynomials\\and the BPS Lie Algebra of a Quiver}
\author{Jiarui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by National Natural Science Foundation of China (No. 12571038)}
\date{}
\begin{abstract}
We determine the lowest term of every nonzero Kac polynomial. The order of vanishing at zero is the sum of $1+(g-1)n$ over the vertices of positive dimension $n$ carrying $g>0$ loops, as conjectured by Hennecart. The coefficient in that degree is a root multiplicity for a loopless quiver obtained by compressing the original quiver along the dimension vector. After a choice of generators, these root spaces are the components of a quotient of the preprojective BPS Lie algebra. The proof uses a nilpotent framing in Hua's generating function. We show that the framed series at zero depends only on the framing dimensions and find the first degree in which distinct Jordan types differ. For a connected set of looped vertices of fixed positive dimensions and a loopless subquiver of finite Dynkin type, the weights of a single irreducible module characterize the nonzero Kac polynomials as the loopless dimensions vary. We also give a character formula for the next coefficient when there is one looped vertex, and prove Hennecart's convergence conjecture as arrow multiplicities grow.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}
Let $Q$ be a finite quiver with vertex set $Q_0$, and write $\N=\{0,1,\ldots\}$. A representation
assigns a vector space $V_v$ to each vertex and a linear map to each arrow. Its \emph{dimension
vector} is $d=(\dim V_v)_{v\in Q_0}\in\N^{Q_0}$, with \emph{support} $\supp d=\{v:d_v>0\}$.
A representation is \emph{absolutely indecomposable} if it remains indecomposable over an algebraic
closure. For $d\ne0$, the \emph{Kac polynomial} $A_{Q,d}(q)$ counts the isomorphism classes of
absolutely indecomposable representations of dimension $d$ over the field $\F_q$ of $q$ elements
for each prime power $q$.
Kac proved polynomiality, integrality, and independence of the orientation of the arrows
\cite{KacGraphs}. Hausel, Letellier, and Rodriguez-Villegas proved that all coefficients are
nonnegative \cite{HLRV}.

For a loopless quiver $P$, let $\mathfrak g_P$ be the symmetric Kac--Moody Lie algebra of its underlying
graph over the rationals $\Q$. We identify a nonzero dimension vector $b$ with the sum of the simple roots
with coefficients $b_v$. Write $\mathfrak g_P[b]$ for the corresponding root space, taken to be
zero if $b$ is not a root. Kac showed that $A_{P,b}$ is nonzero exactly when $b$ is a positive root
\cite[Appendix, Theorem~$1'$]{KacGraphsI}. The \emph{constant-term theorem} identifies $A_{P,b}(0)$ with
$\dim\mathfrak g_P[b]$. Crawley-Boevey and Van den Bergh proved it when the entries of $b$ are relatively
prime \cite{CBVdB}, and Hausel proved it for all $b$ \cite{Hausel}.

Bozec and Schiffmann showed that the constant term vanishes when a vertex in the support of $d$
carries a loop \cite[Proposition~A.1]{BozecSchiffmann}. Hennecart conjectured the exact order of
vanishing \cite[Conjecture~3.1]{Hennecart}. We prove his formula on the support and identify the
coefficient in that degree.

Restricting $Q$ to $\supp d$ does not change $A_{Q,d}$. Denote by $g_v$ the number of loops at $v$ and,
for distinct vertices $u,v$, by $c_{uv}$ the number of arrows joining them in either direction. On the
support of $d$, write $I$ for the vertices with loops and $J$ for those without loops. Define
\[ \nu_Q(d)=\sum_{i\in I}\bigl(1+(g_i-1)d_i\bigr). \]
For a rational function $f(q)$, write $\val f$ for its order at zero, with $\val 0=\infty$, and
$[q^k]f$ for the coefficient of $q^k$ in its Laurent expansion at zero.

\begin{definition}\label{def:compression}
The \emph{loopless compression} of $(Q,d)$ is the pair $(Q_d^\flat,\bar d)$ on $\supp d$. To obtain
$Q_d^\flat$, delete the loops and replace each arrow joining $i\in I$ to $j\in J$ by $d_i$ parallel
arrows with the same orientation. Leave the arrows between distinct vertices within $I$ or within $J$
unchanged. Set $\bar d_i=1$ for $i\in I$ and $\bar d_j=d_j$ for $j\in J$.
\end{definition}

\begin{theorem}\label{thm:main}
For every finite quiver $Q$ and every nonzero dimension vector $d$, the normalized polynomial
$q^{-\nu_Q(d)}A_{Q,d}(q)$ belongs to $\N[q]$. Its constant term is
\[ [q^{\nu_Q(d)}]A_{Q,d}(q)=A_{Q_d^\flat,\bar d}(0)=\dim\mathfrak g_{Q_d^\flat}[\bar d]. \]
This number is positive if and only if $A_{Q,d}\ne0$. In particular, every nonzero $A_{Q,d}$ has
valuation $\nu_Q(d)$.
\end{theorem}

When $I$ is empty, the formula recovers the loopless constant-term theorem on $\supp d$. If every
vertex of $\supp d$ carries a loop and the underlying simple graph $H$ there is connected, the
coefficient is $T_H(1,0)$, where $T_H$ is the Tutte polynomial (Corollary~\ref{cor:thin}). Thus it is
independent of the positive dimensions on that support.

\begin{example}\label{ex:D4}
Start with the Dynkin diagram of type $D_4$. Give its central vertex dimension two and its three leaves
dimension one. Join the center by one edge to a new vertex of dimension two carrying one loop.
Compression replaces this last edge by a double edge (Figure~\ref{fig:D4}). Hua's formula \eqref{eq:Hua}
gives
\[ A_{Q,d}(q)=5q+9q^2+4q^3+q^4,\qquad A_{Q_d^\flat,\bar d}(q)=5+8q+4q^2+q^3. \]
Thus compression recovers the coefficient $5$, while the next coefficients, $9$ and $8$, differ.
Subsection~\ref{subsec:D4} recovers $5$ from a weight multiplicity, and Section~\ref{sec:single-core-second}
explains the coefficient $9$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.88cm,y=.66cm,point/.style={draw,circle,inner sep=0pt,minimum size=12pt,fill=white,font=\footnotesize},line width=.45pt]
\foreach \x/\a/\name in {0/2/A,6.4/1/B}{
  \begin{scope}[xshift=\x cm]
  \node[point] (\name c) at (0,0) {$2$};
  \node[point] (\name f) at (-1.35,0) {$\a$};
  \foreach \k/\xx/\yy in {u/0/.92,v/1.25/0,w/0/-.92}{
    \node[point] (\name\k) at (\xx,\yy) {$1$};
    \draw (\name c)--(\name\k);
  }
  \end{scope}
}
\draw (Af)--(Ac);
\draw (Af.150).. controls +(-.64,.58) and +(-.64,-.58).. (Af.210);
\draw (Bf) to[bend left=13] (Bc);
\draw (Bf) to[bend right=13] (Bc);
\node at (2.88,0) {$\longmapsto$};
\end{tikzpicture}
\caption{Loopless compression. Vertex labels give the dimensions, and orientations are omitted.}\label{fig:D4}
\end{figure}

In Hua's formula, fixing the partitions at the looped vertices gives a \emph{nilpotent framing} on the
loopless subquiver, with a nilpotent endomorphism of an auxiliary space at each vertex. The associated
series has polynomial coefficients. At zero it depends only on the dimensions of the framing
spaces (Theorem~\ref{thm:kernel}). Theorem~\ref{thm:separation} gives the first degree that distinguishes
two Jordan types. At degree $\nu_Q(d)$, only one-part partitions at the looped vertices contribute.
The $c_{ij}$ copies of a size-$d_i$ Jordan block at $j$ may then be replaced by $d_i c_{ij}$
one-dimensional summands. This gives the arrow multiplicities in the compression.

For a fixed $Q$, the compressed root spaces have a common Lie algebra interpretation. The
preprojective \emph{BPS Lie algebra} (Bogomol'nyi--Prasad--Sommerfield) is graded by dimension vector
and cohomological degree, and its graded dimensions give the Kac polynomials \cite{DHS}. With
polynomial degree $k$ corresponding to cohomological degree $-2k$, the sum of the components with
$k>\nu_Q(d)$ is an ideal. At each loopless vertex, take the BPS line in dimension one. At each
looped vertex, take the BPS line in lowest polynomial degree for each positive dimension supported
there. With these lines as generators, the positive part of the \emph{Borcherds--Bozec Lie algebra}
has a canonical split embedding into the BPS Lie algebra (Theorem~\ref{thm:lowest-bps}). The quotient
by the higher-degree ideal is obtained from this subalgebra by killing Lie words that use the
same looped vertex more than once. Choosing bases for the generator lines identifies the
components of the quotient with the compressed root spaces.

With one occupied looped vertex, we can also compare the next coefficients. Suppose its dimension
is one, or each adjacent loopless vertex is linked to it by at least two arrows. The coefficient of
$q^{\nu_Q(d)+1}$ in $A_{Q,d}(q)$ is then at least the coefficient of $q$ in $A_{Q_d^\flat,\bar d}(q)$.
As the loopless dimensions vary, these differences are the weight multiplicities of an explicit
module constructed from tensor products and exterior squares of highest-weight modules
(Theorem~\ref{thm:single-core-second}).

When the occupied looped vertices form a connected graph and the loopless subquiver has finite
Dynkin type, an explicit \emph{Weyl polytope} determines which loopless dimensions give a nonzero
Kac polynomial (Corollary~\ref{cor:dynkin-support}). We also prove Hennecart's convergence conjecture
\cite[Conjecture~3.5]{Hennecart}. Any subset of arrow multiplicities may grow independently while
the others are fixed. The normalized polynomials converge coefficientwise to the expansion of
a rational function at zero, with an explicit bound on when each coefficient stabilizes
(Theorem~\ref{thm:limits}).

\section{Hua's formula and Hall--Littlewood functions}\label{sec:hua}

For a partition $\lambda$, write $|\lambda|$ for its size, $\ell(\lambda)$ for its number of parts,
$m_k(\lambda)$ for the number of parts equal to $k$, and $\lambda'$ for its conjugate. Thus $\lambda'_r$
is the number of parts of size at least $r$. Write
$M_\lambda=\bigoplus_{k\ge1}(\F_q[t]/(t^k))^{m_k(\lambda)}$. Multiplication by $t$ on $M_\lambda$ is
nilpotent of \emph{Jordan type} $\lambda$. The dimension of $\Hom_{\F_q[t]}(M_\lambda,M_\mu)$ is
\[ \langle\lambda,\mu\rangle=\sum_{a,b}\min(\lambda_a,\mu_b)=\sum_{r\ge1}\lambda'_r\mu'_r. \]
Write $b_\lambda(t)=\prod_{k\ge1}\prod_{r=1}^{m_k(\lambda)}(1-t^r)$. The automorphism group of
$M_\lambda$ has order \cite[Ch.~II, (1.6)]{Macdonald}
\begin{equation}\label{eq:aut}
 a_\lambda(q)=q^{\langle\lambda,\lambda\rangle}b_\lambda(q^{-1}).
\end{equation}
The empty partition $\varnothing$ corresponds to the zero module and $a_\varnothing(q)=1$.

For a finite quiver $P$, let $z=(z_u)_u$ be formal variables indexed by its vertices. For a dimension
vector $b$ write $z^b=\prod_u z_u^{b_u}$. For a tuple of partitions $\bla=(\lambda_u)_u$, write
$|\bla|=(|\lambda_u|)_u$. We use \emph{Hua's series}
\[ \ZZ_P(z;q)=\sum_{\bla}\frac{q^{\sum_{a:u\to v}\langle\lambda_u,\lambda_v\rangle}}{\prod_u a_{\lambda_u}(q)}\,z^{|\bla|}, \]
The sum in the exponent is over the arrows of $P$. The coefficients lie in $\Q(q)$, and the constant
term in $z$ is one.
For a series $f$ with zero constant term in $z$, its \emph{plethystic exponential} is
$\Exp(f)=\exp(\sum_{r\ge1}\psi_r(f)/r)$, where the $r$th \emph{Adams operation} $\psi_r$ replaces $q$
and each variable by their $r$th powers. The inverse of $\Exp$, the \emph{plethystic logarithm}, is
$\Logpl F=\sum_{r\ge1}\mu(r)\log(\psi_r F)/r$. Here $\mu$ is the M\"obius function and $\log$ is the
ordinary formal logarithm. Hua's formula \cite[Theorems~4.6 and~4.9]{Hua} reads
\begin{equation}\label{eq:Hua}
 (q-1)\Logpl\ZZ_P(z;q)=\sum_{b\ne0}A_{P,b}(q)z^b.
\end{equation}

\subsection{Hall--Littlewood orthogonality}\label{sec:flags}
Let $\Lambda_\Z$ denote the ring of symmetric functions in the variables $X=(u_1,u_2,\ldots)$, called an
\emph{alphabet}. We use the \emph{Hall scalar product} $(\, ,\, )_{\rm H}$, for which the Schur
functions $s_\lambda$ form an orthonormal basis. For the power sum $p_r(X)=\sum_i u_i^r$, the plethystic
substitutions $X/(1-t)$ and $(q-1)X$ replace $p_r(X)$ by $p_r(X)/(1-t^r)$ and $(q^r-1)p_r(X)$,
respectively. We indicate these substitutions by square brackets and write $D_q f=f[(q-1)X]$ for the
second.

Let $Q_\lambda(X;t)$ be Macdonald's Hall--Littlewood $Q$-function and let
$n(\lambda)=\sum_{a\ge1}(a-1)\lambda_a$. We use the \emph{transformed Hall--Littlewood function} in the
normalization of \cite[(1.4)]{HLRV},
\[ \widetilde H_\lambda(X;q)=q^{n(\lambda)}Q_\lambda[X/(1-q^{-1});q^{-1}]. \]
For nonnegative integers $c_1,\ldots,c_m$ summing to $|\lambda|$, the coefficient of $u_1^{c_1}\cdots
u_m^{c_m}$ counts the flags of $\F_q[t]$-submodules of $M_\lambda$ with successive quotient dimensions
$c_1,\ldots,c_m$ \cite[\S1.4]{Kirillov}. In particular, its specialization to one variable is
$x^{|\lambda|}$, since there is just one flag with a single quotient. Garsia and Procesi
\cite[(I.5)--(I.8)]{GP} identify $\widetilde H_\lambda$ with the graded Frobenius characteristic of
the \emph{Garsia--Procesi ring}. This is the rational cohomology ring of the variety of complete flags
preserved by a complex nilpotent map of type $\lambda$, graded by half the cohomological degree.
Thus the coefficient of $q^k s_\eta$ is the multiplicity of the irreducible symmetric-group
representation indexed by $\eta$ in degree $k$. The degree-zero part consists of the constants, on
which the symmetric group acts trivially. Hence $\widetilde H_\lambda\in\Lambda_\Z[q]$ and
$\widetilde H_\lambda(X;0)=h_{|\lambda|}(X)$, where $h_m=s_{(m)}$ is the complete homogeneous
symmetric function.

We will use the following form of Hall--Littlewood orthogonality. For partitions $\lambda,\mu$ of the
same size,
\begin{equation}\label{eq:orthog}
 \bigl(D_q\widetilde H_\lambda,\widetilde H_\mu\bigr)_{\rm H}
   =a_\lambda(q)\,\delta_{\lambda\mu},
\end{equation}
where $\delta_{\lambda\mu}$ is one for $\lambda=\mu$ and zero otherwise. To see the normalization, write
$t=q^{-1}$. The substitution $D_q$ changes $X/(1-t)$ to $qX$, so $D_q\widetilde
H_\lambda=q^{|\lambda|+n(\lambda)}Q_\lambda(X;t)$. The Hall--Littlewood scalar product is
$(f,g[X/(1-t)])_{\rm H}$. For this product the $Q_\lambda$ are orthogonal with squared norms
$b_\lambda(t)$ \cite[Ch.~III, (4.9) and~(4.11)]{Macdonald}. Since
$|\lambda|+2n(\lambda)=\sum_r(\lambda'_r)^2$, the norm in \eqref{eq:orthog} is precisely \eqref{eq:aut}.

\section{Nilpotent framings}\label{sec:framing}

Recording part multiplicities before taking the plethystic logarithm refines Hua's formula.
Rodriguez-Villegas studied the refinement for a single vertex \cite{RodriguezVillegas}.
The \emph{refined Kac polynomials} sum to the ordinary Kac polynomial. When every vertex has a loop,
Mozgovoy proved their nonnegativity \cite[Theorem~5.1]{MozgovoyDT}, and Hua gave a proof using
auxiliary quivers \cite{HuaRefined}.

Now let $R$ be a finite loopless quiver on $J$, with variables $x=(x_j)_{j\in J}$. A nilpotent
framing specifies a module $M_{\nu_j}$ at each $j$. We fix the Jordan types $\bnu=(\nu_j)_{j\in J}$
and write $w=(|\nu_j|)_{j\in J}$ for the framing dimensions. For a tuple $\bmu=(\mu_j)_{j\in J}$
of partitions on $R$, there are $q^{\langle\mu_j,\nu_j\rangle}$ maps $M_{\mu_j}\to M_{\nu_j}$ of
$\F_q[t]$-modules. Counting these maps gives
\begin{equation}\label{eq:kernel}
 \begin{aligned}
 \ZZ_R(\bnu;x;q)&=\sum_{\bmu}
 \frac{q^{\sum_{a:j\to k}\langle\mu_j,\mu_k\rangle+\sum_{j\in J}\langle\mu_j,\nu_j\rangle}}
 {\prod_{j\in J}a_{\mu_j}(q)}\,x^{|\bmu|},\\
 \TT_{\bnu}(x;q)&=\frac{\ZZ_R(\bnu;x;q)}{\ZZ_R(x;q)} .
 \end{aligned}
\end{equation}
The denominator is Hua's unframed series, whose constant term in $x$ is one. We call $\TT_{\bnu}$ the
\emph{normalized framed series}. Let $R(w)$ be the quiver obtained from $R$ by adding one vertex $f$ and
$w_j$ arrows $j\to f$ for each $j$. Write $\sigma(w)=((1^{w_j}))_{j\in J}$ for the \emph{semisimple
framing}, in which $t$ acts by zero at every vertex.

\begin{theorem}\label{thm:kernel}
For each nilpotent framing $\bnu$ of dimension $w$, the coefficients of $\TT_{\bnu}(x;q)$ belong to
$\Z[q]$. Its value at $q=0$ depends only on $w$ and is given by
\[ \TT_{\bnu}(x;0)=\KK_R(w;x),\qquad \KK_R(w;x):=\sum_{e\in\N^J}A_{R(w),(e,1)}(0)x^e. \]
For the semisimple framing we have
\[ \TT_{\sigma(w)}(x;q)=\sum_{e\in\N^J}A_{R(w),(e,1)}(q)x^e. \]
\end{theorem}

\begin{proof}
To compare all framing types at once, give each $j\in J$ a separate alphabet $X_j$ and form
\[ \mathcal F=\sum_{\bnu}\TT_{\bnu}(x;q)\prod_{j\in J}\frac{\widetilde H_{\nu_j}(X_j;q)}{a_{\nu_j}(q)}. \]
Let $P$ be obtained from $R$ by adding one vertex $f_j$ and one arrow $j\to f_j$ for each $j$. In the
symmetric-function version of Hua's series for $P$ \cite[(1.4)]{HLRV}, use $X_j$ at $f_j$ and the
single variable $x_j$ at $j$. Since $\widetilde H_{\mu_j}(x_j;q)=x_j^{|\mu_j|}$, the resulting series is
$\ZZ_R(x;q)\mathcal F$. Its part of degree zero in all the $X_j$ is $\ZZ_R(x;q)$. Thus
$L=(q-1)\Logpl\mathcal F$ consists of the terms of positive total degree in the $X_j$ in
$(q-1)\Logpl(\ZZ_R\mathcal F)$. By \cite[Theorem~1.4]{HLRV}, the coefficients of $L$ in the
product Schur basis lie in $\Z[q]$.

Apply $D_q$ in every $X_j$, leaving $x$ and $q$ fixed. In one alphabet, let
$H(z)=\sum_{m\ge0}h_m z^m=\prod_i(1-u_i z)^{-1}$. The series
$\sum_{m\ge0}(D_qh_m)z^m=H(qz)/H(z)$ has coefficients in $\Lambda_\Z[q]$ and specializes to $1$ at
$q=1$. Since the $h_m$ generate $\Lambda_\Z$, the substitution preserves integrality and sends
every function of positive degree to a multiple of $q-1$. Every term of $L$ has positive framing
degree, so $B=(D_qL)/(q-1)$ has integral polynomial coefficients. Also $D_q$ commutes with the
Adams operations, which gives $D_q\mathcal F=\Exp(B)$. To check integrality, use finitely many
variables in each alphabet and expand $B$ in monomials in $q$, $x$, and those variables. A term $cM$ with
$c\in\Z$ contributes the factor $(1-M)^{-c}$, and only finitely many terms contribute in each
multidegree in $x$ and the $X_j$. Taking at least $w_j$ variables in $X_j$ recovers degree $w_j$
in the full alphabet.

Let $(D_q\mathcal F)_w$ be the part of degree $w_j$ in each $X_j$, and extend the Hall scalar product to
these alphabets by taking the product of the individual pairings. By \eqref{eq:orthog},
\begin{equation}\label{eq:inverse}
 \TT_{\bnu}(x;q)=\left((D_q\mathcal F)_w,\ \prod_{j\in J}\widetilde H_{\nu_j}(X_j;q)\right)_{\rm H}.
\end{equation}
Since the Schur basis is orthonormal, the pairing has coefficients in $\Z[q]$. At $q=0$ the
second entry is $\prod_jh_{w_j}(X_j)$, so the specialization depends only on $w$.

For the semisimple framing, use the variable $z$ at $f$ in $R(w)$ as in
\cite[proof of Theorem~6.3]{Mozgovoy}. The coefficient $[z]\ZZ_{R(w)}$ comes from the partition
$(1)$ at $f$. It equals $(q-1)^{-1}\ZZ_R(\sigma(w);x;q)$ because $a_{(1)}(q)=q-1$ and
$w_j\langle\mu_j,(1)\rangle=\langle\mu_j,(1^{w_j})\rangle$. Only the ordinary logarithm contributes
to $[z]\Logpl\ZZ_{R(w)}$, giving $[z]\ZZ_{R(w)}/\ZZ_R(x;q)$. Multiplication by $q-1$ and
\eqref{eq:Hua} give the semisimple formula. Specializing it at $q=0$ identifies $\KK_R(w;x)$.
\end{proof}

\subsection{The first degree that distinguishes two Jordan types}
For $t\ge0$ let $C_\lambda(t)=\sum_{r=1}^t\lambda'_r$. For $t\ge1$ this is $\langle\lambda,(t)\rangle$,
the kernel dimension of the $t$th power of a nilpotent map of type $\lambda$. For a series in $x$
with coefficients in $\Z[q]$, let $\val$ be the minimum of the valuations of its coefficients.
The notation $[x_i^b]$ takes the coefficient with exponent $b$ at $i$ and zero at all other vertices.

\begin{theorem}\label{thm:separation}
Fix the framing at all vertices of $R$ except $i$. For distinct partitions $\lambda$ and $\mu$ of the
same size, write $\TT_\lambda$ and $\TT_\mu$ for the normalized series with these respective Jordan
types at $i$. Let $b$ be the first column in which their heights differ, and order the partitions so
that $\delta=\lambda'_b-\mu'_b>0$. With $\kappa=C_\mu(b)-b+1$, we have
\[ \val(\TT_\lambda-\TT_\mu)=\kappa,\qquad [x_i^b](\TT_\lambda-\TT_\mu)=q^\kappa(1+q+\cdots+q^{\delta-1}). \]
\end{theorem}

\begin{proof}
Let $w=|\lambda|=|\mu|$. The columns before $b$ account for the same number of boxes in both
partitions, so $\mu$ has a box in column $b$. Thus $\kappa\ge1$. We first compare the Garsia--Procesi
rings in degrees below $\kappa$. For a partition $\rho$ of $w$, Tanisaki's presentation \cite{Tanisaki}
gives this ring as $\Q[z_1,\ldots,z_w]/I_\rho$, with the symmetric group permuting the variables. For
$0\le t\le w$ and a subset $S$ of $w-t$ variables the corresponding generators of $I_\rho$ are the
elementary symmetric functions $e_r(S)$ with $C_\rho(t)-t<r\le w-t$ \cite[(I.5)--(I.6)]{GP}.

For $t<b$ the generators agree. For $t\ge b$ at which the lists differ, choose $\rho$ from
$\lambda,\mu$ with the smaller value of $C_\rho(t)$. Then $C_\rho(t)<w$, so each of the columns
from $b+1$ to $t$ contains a box. Any generator belonging to just one ideal's list has degree at least
$C_\rho(t)-t+1\ge C_\rho(b)-b+1\ge\kappa$. Hence the ideals have identical homogeneous components below
$\kappa$. Thus $\widetilde H_\lambda\equiv\widetilde H_\mu\pmod{q^\kappa}$, and the pairing
\eqref{eq:inverse} gives $\TT_\lambda\equiv\TT_\mu\pmod{q^\kappa}$.

To prove equality of valuations, set $x_j=0$ for $j\ne i$. A partition of size less than $b$ has all its
parts less than $b$, so it pairs equally with $\lambda$ and $\mu$. At size $b$ only the partition $(b)$
distinguishes them. Since $R$ has no loop at $i$ and $a_{(b)}(q)=q^{b-1}(q-1)$, the coefficient of
$x_i^b$ in the difference of the two numerators in \eqref{eq:kernel} is
\[ \frac{q^{C_\lambda(b)}-q^{C_\mu(b)}}{q^{b-1}(q-1)}=q^\kappa\,\frac{q^\delta-1}{q-1}. \]
All lower coefficients vanish, and the common denominator has constant term one. Division therefore
leaves this coefficient unchanged.
\end{proof}

For example, the types $(2,2)$ and $(3,1)$ have the same first column. Their second columns have heights
two and one, and $C_{(3,1)}(2)=3$. All coefficients of the two series agree modulo $q^2$, while
$[x_i^2](\TT_{(2,2)}-\TT_{(3,1)})=q^2$. If a semisimple type $(1^w)$ is replaced by a different
partition $\rho$ of $w$, the first column already differs, and the first change occurs in degree
$\ell(\rho)$.

If the Jordan types change at several vertices with their sizes fixed, the valuation of the
difference is the minimum of the corresponding values of $\kappa$. Changing one vertex at a time
gives the lower bound. At a vertex $i$ attaining the minimum, the coefficient of $x_i^b$ depends
only on the framing at $i$, so it attains this bound.

\section{The lowest coefficient and loopless compression}\label{sec:leading}
To prove Theorem~\ref{thm:main}, fix a nonempty set $I$ of looped vertices and positive dimensions
$d_I=(d_i)_{i\in I}$. Restrict $Q$ to the full subquiver on $I$ and the set $J$ of loopless
vertices. Let $R$ be the subquiver on $J$, and let $e$ vary in $\N^J$ with $d=(d_I,e)$. Define $H$
to be the simple graph on $I$ in which $i$ and $k$ are adjacent
when $c_{ik}>0$. For $B\subseteq I$ define the framing dimensions $w(B)$ on $R$ by
$w_j(B)=\sum_{i\in B}d_ic_{ij}$. Let $\Pi_H$ be the set of partitions $\pi$ of $I$ into independent
sets of $H$. Write $s=|I|$ and $|\pi|$ for the number of parts of $\pi$.

\begin{proposition}\label{prop:cumulant}
For every $e\in\N^J$, the polynomial $A_{Q,(d_I,e)}$ is divisible by $q^{\nu_Q(d)}$. Its coefficient in
that degree is $[x^e]\CC_{H,w}(x)$, where
\begin{equation}\label{eq:cumulant}
 \CC_{H,w}(x)=\sum_{\pi\in\Pi_H}
 (-1)^{s+|\pi|}(|\pi|-1)!\prod_{B\in\pi}\KK_R(w(B);x).
\end{equation}
Here $\KK_R$ is the specialization in Theorem~\ref{thm:kernel}.
\end{proposition}

\begin{proof}
In Hua's series $\ZZ_Q$, use $y_i$ at $i\in I$ and $x_j$ at $j\in J$. Divide by the restriction
$\ZZ_R$ at $y=0$, then substitute $q^{-(g_i-1)}y_i$ for $y_i$. Call the resulting series $W$, with
constant term $1$ in $y$. Division by $\ZZ_R$ removes only terms independent of $y$ from the
plethystic logarithm, and the substitution commutes with Adams operations. Hence \eqref{eq:Hua} gives
\[ (q-1)[y^{d_I}x^e]\Logpl W=q^{-\sum_{i\in I}(g_i-1)d_i}A_{Q,(d_I,e)}(q). \]

For fixed partitions $(\lambda_i)_{i\in I}$, let $\nu_j$ be the Jordan type of
$\bigoplus_{i\in I} M_{\lambda_i}^{\oplus c_{ij}}$ at $j\in J$. After summing over all partitions on
$J$, its contribution to $W$ is
\[ \TT_{\bnu}(x;q)\,q^{\sum_{\{i,k\}\subseteq I}c_{ik}\langle\lambda_i,\lambda_k\rangle} \prod_{i\in I} y_i^{|\lambda_i|}\frac{q^{g_i\langle\lambda_i,\lambda_i\rangle-(g_i-1)|\lambda_i|}}{a_{\lambda_i}(q)}. \]
The sum in the exponent is over unordered pairs of distinct vertices. The series $\TT_{\bnu}$
is regular at zero by Theorem~\ref{thm:kernel}. For $\lambda=\lambda_i$, the rational factor at $i$
has order
\[ (g_i-1)\bigl(\langle\lambda,\lambda\rangle-|\lambda|\bigr)+\sum_{k\ge1}\binom{m_k(\lambda)+1}{2}\ \ge\ \ell(\lambda), \]
by \eqref{eq:aut}, since $\langle\lambda,\lambda\rangle\ge|\lambda|$ and
$\ell(\lambda)=\sum_k m_k(\lambda)$. For $\lambda=(n)$ with $n\ge1$ this factor is $q/(q-1)$.

In any product of terms from $W-1$ contributing to $y^{d_I}$, every vertex of $I$ must occur. The
partitions in such a product therefore have at least $s$ parts in all, giving order at least $s$.
After applying $\psi_r$,
a product contributing to $y^{d_I}$ must still involve every vertex, and its order is at least $rs$.
This gives the divisibility and leaves only the ordinary logarithm in degree $s$.

In degree $s$, each vertex $i$ occurs once, with partition $(d_i)$. The vertices in any one factor
must form an independent set $B$ of $H$, since an edge within $B$ would raise the exponent of $q$.
For such a set the edge exponent is zero and the framed series contributes $\KK_R(w(B);x)$ by
Theorem~\ref{thm:kernel}. A partition into $h$ independent sets contributes in $h!$ orders, each
with logarithm coefficient $(-1)^{h-1}/h$. The $s$ single-part factors together with $q-1$ give the
sign $(-1)^{s-1}$, yielding \eqref{eq:cumulant}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $I=\varnothing$ the assertions follow from the constant-term theorem, Kac's root criterion, and
positivity \cite{Hausel,KacGraphsI,HLRV}. Suppose $I\ne\varnothing$ and restrict to $\supp d$.
Add one loop at each $i\in I$ to $Q_d^\flat$ to obtain $P$. In dimension $\bar d_i=1$, each new loop
acts by a scalar. The $q^s$ scalar choices preserve absolute indecomposability and give distinct
isomorphism classes over $\F_q$. Thus $A_{P,\bar d}(q)=q^s A_{Q_d^\flat,\bar d}(q)$. The data $R,H,w$
in \eqref{eq:cumulant} agree for $(Q,d)$ and $(P,\bar d)$, so the two normalized polynomials have
the same constant term. Since $\nu_P(\bar d)=s$, this constant is $A_{Q_d^\flat,\bar d}(0)$, the
required root multiplicity by the loopless constant-term theorem.

Suppose $A_{Q,d}\ne0$. By orientation independence, we may direct the arrows between $I$ and $J$
toward $I$. Choose an absolutely indecomposable representation $X$ of dimension $d$ over a finite
field and a basis of each $X_i$ for $i\in I$. In the compressed representation $Y$, the
$d_i$ coordinate maps of each arrow $j\to i$ are the maps into the one-dimensional space at $i$.
The maps within $J$ are those of $X$, and each arrow between distinct vertices of $I$ acts by $1$.

An endomorphism of $Y$ gives an endomorphism of $X$ by using its scalar at $i$ on all of $X_i$ and
its original maps on $J$. The scalars agree at adjacent vertices of $I$, and the coordinate maps
recover the arrow equations between $J$ and $I$. This gives a unital injection
$\End(Y)\hookrightarrow\End(X)$, also over an algebraic closure. Since $X$ has no
nontrivial idempotent endomorphism over that closure, neither does $Y$. Thus $Y$ is absolutely
indecomposable. Kac's root criterion \cite[Appendix]{KacGraphsI} shows that $\bar d$ is a root of the
compressed quiver. Positivity of the other coefficients follows from \cite{HLRV}. In particular, the two
dimension vectors admit absolutely indecomposable representations over the same finite fields, since a
nonzero Kac polynomial is positive at every prime power.
\end{proof}

By \eqref{eq:cumulant}, the lowest coefficient depends only on $R$, the integers $d_ic_{ij}$
for $i\in I$, $j\in J$, and the simple graph $H$. In particular it is independent of the positive
number of loops at each $i$ and the positive arrow multiplicities between adjacent vertices of $I$.

\begin{corollary}\label{cor:thin}
Suppose every vertex of $\supp d$ carries a loop and the underlying simple graph $H$ on $\supp d$ is
connected. Then $[q^{\nu_Q(d)}]A_{Q,d}(q)=T_H(1,0)$.
\end{corollary}
\begin{proof}
By \eqref{eq:cumulant} we may take one edge between each pair of adjacent vertices. Compression now
gives an orientation of $H$ with dimension one at every vertex. Its Kac polynomial is $T_H(1,q)$ by the
formula of Abdelgadir, Mellit, and Rodriguez-Villegas \cite[Corollary~3.6]{AMRV}. Theorem~\ref{thm:main}
gives the result at $q=0$.
\end{proof}

The same root multiplicity is the absolute value of the linear coefficient of the chromatic polynomial
of $H$, by Venkatesh and Viswanath \cite[Corollary~1.2]{VenkateshViswanath}.

\section{The lowest quotient of the BPS Lie algebra}\label{sec:lowest-bps}

Although the compressed quiver depends on $d$, its root spaces in degrees $\bar d$ are the graded
components of one Lie algebra over $\Q$. We construct that algebra and identify it with a quotient
of the preprojective BPS Lie algebra of $Q$.

\subsection{The Borcherds--Bozec quotient}\label{sec:fixed}

Let $Q_0^{\rm re}$ be the set of \emph{real vertices} (those without loops) and $Q_0^{\rm im}$ the set of
\emph{imaginary vertices} (those with loops). Let $\epsilon_v$ be the dimension vector with a single $1$
at $v$.

Bozec's construction for quivers with loops extends the theory of generalized Kac--Moody algebras
\cite{Borcherds,Bozec,BozecCrystals}. Let $\mathfrak n_Q^{\rm BB,+}$ be the positive part of the
\emph{Borcherds--Bozec Lie algebra} \cite{HennecartBB}. Its root multiplicities are the constant terms
of the Kac polynomials for \emph{$1$-nilpotent representations}, in which the loops at each vertex
strictly lower a common flag \cite[Theorem~6.2 in the arXiv version]{BSV}. G\"osmann studies the
constant-term problem for \emph{nilpotent representations}, in which each oriented cycle acts
nilpotently \cite[\S\S2--4]{Gosmann}. For ordinary Kac polynomials we will use a quotient of
$\mathfrak n_Q^{\rm BB,+}$.

We recall the presentation of $\mathfrak n_Q^{\rm BB,+}$ \cite[\S7.6.1]{DHS}. There is one generator $e_j$
of degree $\epsilon_j$ for each real vertex $j$, and one generator $e_{i,n}$ of degree $n\epsilon_i$ for
each imaginary vertex $i$ and each $n\ge1$. Write $(\, ,\,)_Q$ for the symmetric bilinear form with
$(\epsilon_v,\epsilon_v)_Q=2-2g_v$ and $(\epsilon_u,\epsilon_v)_Q=-c_{uv}$ for $u\ne v$. Generators of
orthogonal degrees commute. For a real vertex $j$ and any other generator $u$ of degree $\gamma$, the
Serre relation is $(\operatorname{ad}e_j)^{1-(\epsilon_j,\gamma)_Q}u=0$, where $\operatorname{ad}e_j$
denotes bracketing with $e_j$. These are all the defining relations.

Each defining relation is homogeneous in the number of occurrences of generators at each vertex.
The span of the Lie words with at least two generator occurrences at some imaginary vertex is an
ideal, since bracketing preserves the repetition. Write $\mathfrak l_Q$ for the quotient by this ideal.
Write $\mathfrak n^+_{Q_d^\flat}$ for the positive part of the Kac--Moody algebra of the compressed quiver.

\begin{proposition}\label{prop:fixed}
For $d\ne0$, matching $e_{i,d_i}$ and $e_j$ on $\supp d$ with the corresponding Chevalley generators
induces an isomorphism of vector spaces
\[ (\mathfrak l_Q)_d \cong \mathfrak n^+_{Q_d^\flat}[\bar d]. \]
In particular, $\dim(\mathfrak l_Q)_d=[q^{\nu_Q(d)}]A_{Q,d}(q)$.
\end{proposition}
\begin{proof}
A word of degree $d$ in $\mathfrak l_Q$ uses $e_{i,d_i}$ once for each imaginary vertex in $\supp d$
and $e_j$ exactly $d_j$ times at each real vertex. These are the same words that occur in degree
$\bar d$ for $Q_d^\flat$. The commutation relations agree, as do the Serre relations at real vertices
of $Q$, with exponent $1+d_i c_{ij}$ for $e_j$ acting on $e_{i,d_i}$. At a formerly imaginary vertex,
any additional Serre relation involves at least two copies of its generator, so cannot affect degree
$\bar d$. The dimension formula now follows from Theorem~\ref{thm:main}.
\end{proof}

\subsection{Identification with the BPS quotient}

The \emph{preprojective algebra} $\Pi_Q$ over $\C$ is the path algebra of the doubled quiver, with a
reverse arrow $a^*$ for each arrow $a$ of $Q$, modulo the relation $\sum_a(aa^*-a^*a)=0$.
Davison and Meinhardt introduced the BPS Lie bracket for quivers with potential
\cite[\S1.7]{DavisonMeinhardt}. We use the preprojective construction of Davison, Hennecart, and
Schlegel Mejia and write $\mathfrak b_Q$ for the positive BPS Lie algebra, the ordinary global
cohomology of the BPS Lie algebra sheaf with rational coefficients \cite[(1.1)--(1.3)]{DHS}.
We use the Hall multiplication with the sign twist $(-1)^{\chi_Q(d,e)}$, where
$\chi_Q(d,e)=\sum_v d_ve_v-\sum_{a:u\to v}d_u e_v$ is the Euler form of $Q$ \cite[\S8.2]{DHS}.

The BPS Lie algebra is graded by dimension vector and by cohomological degree, which is even and
nonpositive. Write $\mathfrak b_{d,k}$ for the component of dimension vector $d$ and cohomological
degree $-2k$. We call $k$ the \emph{polynomial degree}. Davison used the tripled quiver to prove
Kac positivity \cite[Theorem~4.5]{DavisonPurity}. Its BPS character is given by the Kac polynomial
\cite[\S4.2.1, (51)]{Davison}. By dimensional reduction \cite[Proposition~8.4 and (9.5)]{DHS}, our
grading convention gives
\begin{equation}\label{eq:bps-graded-character}
 \dim\mathfrak b_{d,k}=[q^k]A_{Q,d}(q).
\end{equation}
Thus $\mathfrak b_{d,k}=0$ for $k<\nu_Q(d)$ by Theorem~\ref{thm:main}.

The bracket adds both dimension vectors and polynomial degrees. For $I(d)=Q_0^{\rm im}\cap\supp d$,
we have
\[ \nu_Q(d)+\nu_Q(e)-\nu_Q(d+e)=|I(d)\cap I(e)|. \]
Thus a bracket lies above the lowest polynomial degree in dimension $d+e$ if either input is above
its lowest degree or $I(d)\cap I(e)\ne\varnothing$. Hence
$\mathfrak i_{>\nu}=\bigoplus_{d\ne0,\,k>\nu_Q(d)}\mathfrak b_{d,k}$ is a Lie ideal.
We call $\mathfrak b_Q/\mathfrak i_{>\nu}$ the \emph{lowest quotient}, with components
$\mathfrak b_{d,\nu_Q(d)}$.

We will use the presentation of $\mathfrak b_Q$ by Davison, Hennecart, and Schlegel Mejia
\cite[Theorem~1.2, (1.3), and \S6.4]{DHS}. Its space of generators $G=\bigoplus_{d,k}G_{d,k}$ is the
global cohomology of their primitive summands, with the same two gradings as $\mathfrak b_Q$. The
defining relations are the Serre relations at real simple roots and commutations for orthogonal simple
roots. In particular $G$ embeds in $\mathfrak b_Q$ and maps isomorphically onto its abelianization
$\mathfrak b_Q/[\mathfrak b_Q,\mathfrak b_Q]$. Davison constructs a Lie homomorphism from the algebra
generated by primitive summands supported at single vertices
\cite[Proposition~7.5]{Davison}. We use the lowest nonzero degree at each such dimension vector and
write
\[ E_j=\mathfrak b_{\epsilon_j,0}\quad(j\in Q_0^{\rm re}),\qquad E_{i,n}=\mathfrak b_{n\epsilon_i,\,1+(g_i-1)n}\quad(i\in Q_0^{\rm im},\ n\ge1). \]
Each is a line by Theorem~\ref{thm:main} and \eqref{eq:bps-graded-character}. Denote this family of
lines by $E$. Write $\mathfrak n_Q^{\rm BB,+}(E)$ for the Lie algebra given by the presentation of
Subsection~\ref{sec:fixed} with $E_j$ and $E_{i,n}$ in place of the respective generator spans. The
relations hold for every choice of vectors in the indicated lines. As before, $\mathfrak l_Q(E)$ is the
quotient by words with a repeated imaginary vertex.

\begin{theorem}\label{thm:lowest-bps}
The inclusions of the lines $E$ induce a canonical split injection of graded Lie algebras $\mathfrak
n_Q^{\rm BB,+}(E)\hookrightarrow\mathfrak b_Q$. Composing with the projection to the lowest quotient
gives a canonical isomorphism
\[ \mathfrak l_Q(E)\xrightarrow{\ \sim\ }\mathfrak b_Q/\mathfrak i_{>\nu}. \]
After a choice of bases for the lines $E$, the component of dimension vector $d$ identifies with the
compressed root space $\mathfrak n^+_{Q_d^\flat}[\bar d]$.
\end{theorem}
\begin{proof}
Each line in $E$ is the corresponding homogeneous component of $G$. A simple vector $\epsilon_j$
cannot split into two nonzero dimension vectors. Any such splitting of $n\epsilon_i$ has both
summands supported at $i$, so the bracket lies in strictly higher polynomial degree. Hence
abelianization is an isomorphism in the bidegrees of the lines in $E$.

The defining relations involving only generators in $E$ are those of Subsection~\ref{sec:fixed}.
Every other defining relation contains a generator from another homogeneous component of $G$ and
vanishes under projection to the lines in $E$. Inclusion and projection thus induce Lie homomorphisms
whose composite on $\mathfrak n_Q^{\rm BB,+}(E)$ is the identity.

Consider now a word in $E$ of dimension vector $d$. If $r_i$ counts its occurrences at $i\in I(d)$, its
polynomial degree is $\nu_Q(d)+\sum_{i\in I(d)}(r_i-1)$. It lies above $\nu_Q(d)$ precisely when some
$r_i\ge2$. The induced map $\mathfrak l_Q(E)\to\mathfrak b_Q/\mathfrak i_{>\nu}$ is therefore injective.
By Proposition~\ref{prop:fixed} and \eqref{eq:bps-graded-character}, the two sides have the same
dimension in each dimension vector. This proves the isomorphism.
\end{proof}

By the graded comparison of Botta and Davison \cite[Theorem~B and Proposition~3.8]{BottaDavison},
Theorem~\ref{thm:lowest-bps} also describes the quotient of the positive part of the Maulik--Okounkov
Lie algebra over $\Q$ \cite{MaulikOkounkov} by the components in cohomological degrees below
$-2\nu_Q(d)$ in each dimension vector $d$.

Applying Theorem~\ref{thm:lowest-bps} to the loopless quiver $Q_d^\flat$ identifies its degree-zero BPS space in
dimension $\bar d$ with the same root space. Once the generator lines are identified, can an algebraic
correspondence between the moduli stacks of $\Pi_Q$-representations of dimension $d$ and
$\Pi_{Q_d^\flat}$-representations of dimension $\bar d$ induce this isomorphism on BPS cohomology,
from degree $-2\nu_Q(d)$ to degree zero? Example~\ref{ex:D4} shows why we ask only about these degrees.
Davison and Hennecart construct a flag correspondence to a smooth framed preprojective stack
for a quiver with added legs \cite[\S6.1]{DavisonHennecart}. Their comparison identifies
\emph{affinized BPS cohomology}, obtained by adjoining a polynomial variable of degree two,
with the sign-isotypic cohomology of that stack capped with its fundamental class
\cite[Theorem~1.4]{DavisonHennecart}.

For adjacent imaginary vertices $i,j$ and $m,n\ge1$, the bracket of $E_{i,m}$ and $E_{j,n}$ spans a
line, since the compressed root space of degree $(1,1)$ has dimension one. Bracketing again with a
generator at $i$ or $j$ gives zero in the lowest quotient.

Let $C^{\rm abs}_{Q,d}(q)$ be the \emph{absolutely cuspidal polynomial} of Bozec and Schiffmann
\cite{BozecSchiffmann}. In terms of the BPS presentation, its coefficient at $q^k$ is $\dim G_{d,k}$
\cite[(9.4)--(9.6) and Theorem~9.5]{DHS}.

\begin{corollary}\label{cor:cuspidal-bottom}
For $d\ne0$ the polynomial $C^{\rm abs}_{Q,d}(q)$ is divisible by $q^{\nu_Q(d)}$. The coefficient in
this degree is $1$ if $d=\epsilon_j$ for some real vertex $j$ or $d=n\epsilon_i$ for some imaginary
vertex $i$ and $n\ge1$. In every other case it is $0$.
\end{corollary}
\begin{proof}
Divisibility follows from $G_{d,k}\subseteq\mathfrak b_{d,k}$. By Theorem~\ref{thm:lowest-bps}, words in
$E$ span $\mathfrak b_{d,\nu_Q(d)}$. In the abelianization only the single generators survive, giving the
claimed coefficients.
\end{proof}

\section{Highest-weight characters on the loopless subquiver}\label{sec:characters}

Let $R$ be a loopless quiver on $J$. For its symmetric Kac--Moody algebra $\mathfrak g_R$, write
$\alpha_j,\alpha_j^\vee$ for the simple roots and coroots and choose fundamental weights $\omega_j$
dual to the coroots. Set $\Lambda(w)=\sum_j w_j\omega_j$ for $w\in\N^J$. For a dominant integral
weight $\Lambda$, let $L_R(\Lambda)$ be the irreducible integrable module with highest weight $\Lambda$
and weight spaces $L_R(\Lambda)_\mu$.

In the framed quiver $R(w)$ of Theorem~\ref{thm:kernel}, Mozgovoy's multiplicity theorem
\cite[Theorem~1]{MozgovoyWeights} identifies the multiplicity of the root $(e,1)$ with the multiplicity
of the weight $\Lambda(w)-\sum_j e_j\alpha_j$ in $L_R(\Lambda(w))$. The loopless constant-term theorem
therefore gives
\begin{equation}\label{eq:highest}
 \KK_R(w;x)=\sum_{e\in\N^J}\dim L_R(\Lambda(w))_{\Lambda(w)-\sum_j e_j\alpha_j}\,x^e.
\end{equation}
Theorem~\ref{thm:kernel} identifies \eqref{eq:highest} with the specialization for every nilpotent
framing of dimensions $w$.

Combining \eqref{eq:cumulant} and \eqref{eq:highest} expresses the lowest coefficients as signed sums
of products of weight multiplicities. The parabolic denominator identity of Kang and Kim
\cite[Proposition~4.3]{KangKim} gives the same partition sum. Take $J$ to be the set of real vertices
and view the vertices of $H$ as imaginary simple roots. The correction terms are indexed by
independent sets of imaginary vertices. In the negative logarithm, the terms using each imaginary
vertex once therefore correspond to partitions into independent sets.
Chakraborty, Saha, and Venkatesh \cite{CSV2026} study the case of a single pair of vertices joining
the real and imaginary subdiagrams.

\begin{corollary}\label{cor:character}
Suppose $R$ is a disjoint union of simply laced Dynkin quivers. Let $H$ be a simple graph on
$\{1,\dots,s\}$, with $s\ge1$, and let $\Lambda_1,\dots,\Lambda_s$ be dominant integral weights of
$\mathfrak g_R$. With $\ch$ denoting the formal character, the sum
\[ \sum_{\pi\in\Pi_H}(-1)^{s+|\pi|}(|\pi|-1)!\prod_{B\in\pi}\ch L_R\Bigl(\sum_{i\in B}\Lambda_i\Bigr) \]
is the character of a finite-dimensional $\mathfrak g_R$-module. In particular, its expansion in
irreducible characters has nonnegative integer coefficients.
\end{corollary}
\begin{proof}
Adjoin an orientation of $H$ to $R$ and join each vertex $i$ of $H$ to $j\in J$ by
$\Lambda_i(\alpha_j^\vee)$ arrows of arbitrary orientation. Write $P$ for the resulting loopless quiver.
In $\mathfrak g_P$ let $V$ be the sum of the negative root spaces whose coefficients at the vertices
of $H$ are all $-1$. The root operators of $\mathfrak g_R$ preserve these coefficients, so $V$ is a
$\mathfrak g_R$-module under the adjoint action.

If the coefficients at $j\in J$ are $-e_j$, the corresponding $\mathfrak g_R$-weight is
$\sum_i\Lambda_i-\sum_j e_j\alpha_j$. Its multiplicity equals the multiplicity of the opposite root in
$\mathfrak g_P$. Add a loop at each new vertex and give all these vertices dimension one. Compression
recovers $P$, so \eqref{eq:cumulant} and Theorem~\ref{thm:main} give the series $\CC_{H,w}$ for these
multiplicities, with $w_j(B)=\sum_{i\in B}\Lambda_i(\alpha_j^\vee)$. The character of $V$ follows by
substituting $x_j=e^{-\alpha_j}$ and multiplying by $e^{\sum_i\Lambda_i}$, where $e^\lambda$ denotes
the formal monomial of weight $\lambda$. Each character in the formula has finite support, so $V$
is finite-dimensional. Complete reducibility gives the last assertion.
\end{proof}

\begin{corollary}\label{cor:dynkin-support}
Suppose $H$ in Corollary~\ref{cor:character} is connected, and let $V$ be the module with the
character given there. Write $\Lambda=\sum_i\Lambda_i$, $W_R$ for the Weyl group and $Q_R$ for the root
lattice. Then $V$ contains exactly $T_H(1,0)$ copies of $L_R(\Lambda)$. The weights of $V$ are
precisely the weights of $L_R(\Lambda)$, namely the points of $\Lambda+Q_R$ in the convex hull
$\operatorname{conv}(W_R\Lambda)$ of the Weyl orbit.
Consequently, for $d=(d_I,e)$ with $e\in\N^J$, take $\Lambda_i(\alpha_j^\vee)=d_i c_{ij}$ and
$\mu=\Lambda-\sum_{j\in J}e_j\alpha_j$. Then $A_{Q,d}$ is nonzero exactly when
$\mu\in\operatorname{conv}(W_R\Lambda)$. Its coefficient in degree $\nu_Q(d)$ is at least
$T_H(1,0)\dim L_R(\Lambda)_\mu$.
\end{corollary}
\begin{proof}
Each tensor product in the character formula has a highest-weight line of weight $\Lambda$, and all
its weights lie in $\Lambda-\sum_j\N\alpha_j$. Taking $e=0$ in Proposition~\ref{prop:cumulant} leaves
only the vertices of $H$, so $\dim V_\Lambda=T_H(1,0)>0$ by Corollary~\ref{cor:thin}. Complete
reducibility gives exactly this many copies of $L_R(\Lambda)$ and the claimed lower bound.

Conversely, take a weight $\mu$ of $V$ and let $\mu^+$ be the dominant weight in its Weyl orbit.
Since $\mu^+$ is still a weight of $V$, the difference $\Lambda-\mu^+$ is a nonnegative integral
combination of simple roots. The finite-type highest-weight theorem
\cite[\S11.2 and Proposition~11.3(a)]{Kac} then gives $\mu^+$, and hence $\mu$, as a weight of
$L_R(\Lambda)$. The same theorem describes these weights by the convex hull of the Weyl orbit,
component by component if $R$ is disconnected. For the specified attachment weights, $\dim V_\mu$
is the coefficient in degree $\nu_Q(d)$ by \eqref{eq:cumulant}, so Theorem~\ref{thm:main} gives the
nonvanishing criterion.
\end{proof}

The weight sets can differ when $H$ is disconnected. For type $A_1$ with fundamental weight $\omega$,
take two nonadjacent vertices with weights $\Lambda_1=\Lambda_2=\omega$. The character in
Corollary~\ref{cor:character} is $\ch(L_R(\omega)\otimes L_R(\omega))-\ch L_R(2\omega)=\ch L_R(0)$,
so only the zero weight occurs.

\subsection{The \texorpdfstring{$D_4$}{D4} example}\label{subsec:D4}
In Example~\ref{ex:D4} write $\alpha_c$ for the central simple root and $\alpha_1,\alpha_2,\alpha_3$ for
the three others. The highest root $\theta=2\alpha_c+\alpha_1+\alpha_2+\alpha_3$ is the central
fundamental weight. The two arrows to the new vertex in the compressed quiver give highest weight
$2\theta$. The dimension vector on $D_4$ is the coefficient vector of $\theta$, so \eqref{eq:highest}
identifies the lowest coefficient with $\dim L_R(2\theta)_\theta$.

Let $v$ be a highest-weight vector and $f_j$ the lowering operator at $j$. In the highest-weight
presentation \cite{Kac}, the three leaf operators kill $v$. The relation $f_c^3v=0$ has no effect at
weight $\theta$, since $\theta$ has coefficient two at $\alpha_c$. Order the negative root vectors with
the three leaf vectors last. By the Poincar\'e--Birkhoff--Witt theorem, the surviving monomials in
this weight use only the negative root vectors for roots involving $\alpha_c$. The corresponding
positive roots are $\theta$ and the eight roots $\alpha_c+\sum_{j\in S}\alpha_j$ for
$S\subseteq\{1,2,3\}$. To lower the weight by $\theta$ we can use the single vector for $-\theta$ or
a product indexed by two complementary subsets. There are four unordered complementary pairs, so
the multiplicity is $1+4=5$.

\section{The next coefficient for one looped vertex}\label{sec:single-core-second}
Fix dimension $n\ge1$ at a vertex with $g\ge1$ loops and dimension zero at every other vertex with
loops. Let $R$ be the full subquiver on the vertices without loops. Write $J$ for its vertex set
and $c_j$ for the number of arrows between $j\in J$ and the vertex of dimension $n$. With
$c=(c_j)_{j\in J}$, sum over $e\in\N^J$ to compare the original and compressed polynomials.
\[ F_n(x;q)=q^{-1-(g-1)n}\sum_e A_{Q,(n,e)}(q)x^e,\qquad P_n(x;q)=\sum_e A_{R(nc),(e,1)}(q)x^e. \]
For $a\ge1$, let $T_a$ be the normalized framed series with $c_j$ Jordan blocks of size $a$ at each $j$.
By Theorem~\ref{thm:kernel} and \eqref{eq:highest}, $K_a(x):=T_a(x;0)$ is the \emph{normalized character}
of $L_a:=L_R(a\Lambda(c))$. In such a character relative to a weight $\Lambda$, the coefficient of
$x^e$ is the multiplicity of $\Lambda-\sum_j e_j\alpha_j$, with $\Lambda=a\Lambda(c)$ here.

\begin{theorem}\label{thm:single-core-second}
The series $[q](F_n-T_n)$ is the normalized character, relative to $n\Lambda(c)$, of the module
\begin{equation}\label{eq:one-core-correction}
 \left(\bigoplus_{\substack{a+b=n\\1\le a<b}} W_{a,b}\right)\ \oplus\
 \begin{cases}\bigwedge^2 L_{n/2},&n\ \text{even},\\0,&n\ \text{odd},\end{cases}
 \qquad
 W_{a,b}=
 \begin{cases}
  (L_a\otimes L_b)/L_n,&g=1,\\
  L_a\otimes L_b,&g\ge2 .
 \end{cases}
\end{equation}
In the quotient, the copy of $L_n$ is generated by a tensor of highest-weight vectors.
Moreover, $[q]T_n=[q]P_n$ if and only if $n=1$ or no $c_j$ equals one. Under this condition,
\eqref{eq:one-core-correction} also gives $[q](F_n-P_n)$. Thus, for every $e$, the coefficient of
$q^{2+(g-1)n}$ in the original polynomial is at least the coefficient of $q$ after compression.
\end{theorem}
\begin{proof}
Use the series $W$ from the proof of Proposition~\ref{prop:cumulant}, with $y$ the variable at the
looped vertex. Since $F_n=(q-1)q^{-1}[y^n]\Logpl W$, we need $W$ modulo $q^3$. A one-part partition
$(a)$ contributes $y^aqT_a/(q-1)$. For $(b,a)$ with $a<b$, \eqref{eq:aut} gives the rational factor
$q^{2+2(g-1)a}/(1-q)^2$, multiplied by a framed series with constant term $K_{a+b}$ and by $y^{a+b}$.
The valuation formula in that proof gives order at least three for a pair of equal parts and for
any partition with at least three parts. Thus, with $\delta_{g,1}$ the Kronecker delta,
\[ U:=W-1\equiv \frac{q}{q-1}\sum_{a\ge1}T_a(x;q)y^a+\delta_{g,1}q^2\sum_{1\le a<b}K_{a+b}(x)y^{a+b}\pmod {q^3}. \]
The congruence holds coefficientwise in $x,y$. Modulo $q^3$, the plethystic logarithm is
$U-\tfrac12 U^2-\tfrac12\psi_2(U)$, where $\psi_2$ squares $q$, $y$, and each $x_j$. The one-part
terms of $U$ give $T_n$. Each pair $a<b$ with $a+b=n$ contributes $K_aK_b-\delta_{g,1}K_n$
to $[q](F_n-T_n)$. This is the normalized character of $W_{a,b}$, since the tensor of
highest-weight vectors generates one copy of $L_n$ \cite{Kac}. If $n=2a$, the remaining
contribution is $(K_a(x)^2-K_a(x^2))/2$, the normalized character of $\bigwedge^2 L_a$, with
$x^2=(x_j^2)_{j\in J}$. In any type, a coefficient of a product of normalized characters sums over
finitely many decompositions of $e$ into nonnegative dimension vectors.

By Theorem~\ref{thm:kernel}, $P_n$ has semisimple framing of dimensions $nc_j$. If $n=1$ or $c=0$,
the framings of $T_n$ and $P_n$ coincide. Otherwise their first columns at each $j$ with $c_j>0$
have heights $c_j$ and $nc_j$. Theorem~\ref{thm:separation} and its extension to several vertices
give $\val(P_n-T_n)=\min_{j:c_j>0}c_j$, proving the criterion.
\end{proof}

Take two vertices of dimension two joined by two arrows, and add one loop at one vertex.
The normalized original polynomial and the compressed polynomial are
\[ 1+2q+3q^2+q^3+q^4,\qquad 1+q+2q^2+q^3+q^4. \]
Hennecart computed the first polynomial in \cite[\S3.3.2]{Hennecart}. For the second, orient the four
arrows toward the vertex of dimension one. They define a map $\F_q^2\to\F_q^4$. Its kernel splits
off, while injectivity forces every endomorphism to be scalar. The absolutely indecomposable
representations therefore correspond to planes in $\F_q^4$. The linear coefficients differ by one, the multiplicity of
weight zero in the exterior square of the three-dimensional irreducible $\mathfrak{sl}_2$-module.

When every positive $c_j$ is at least two, can one construct a geometric inclusion from the
compressed BPS space in polynomial degree one to the original space one degree above the
valuation, with cokernel multiplicities given by \eqref{eq:one-core-correction}?

In Example~\ref{ex:D4}, the looped vertex is joined to the center of $D_4$ by a single arrow.
Let $e$ be the dimension vector of the highest root $\theta$ from Subsection~\ref{subsec:D4}.
The framing for $T_2$ has type $(2)$ at the center and is empty at the leaves. A central partition
with $t$ parts gives the factor $1+q^tu/(q-1)$ at a leaf with variable $u$, modulo $u^2$.
Dividing both series in \eqref{eq:kernel} by the product of the leaf factors for the empty
central partition changes this to $1+(q^t-1)u/(q-1)$. Taking the coefficient at the chosen
dimensions gives
\[ [x^e]T_2=\frac{q+1}{q}+\frac{(q+1)^3}{q(q-1)}-\frac{8}{q-1}=5+q. \]
The partitions $(2)$ and $(1,1)$ at the center give the first two terms. The third is the contribution
of the product of the terms linear in the central variable when expanding the quotient.

Here $L_1$ is the adjoint module of $D_4$. In its exterior square, four dimensions at weight
$\theta$ come from wedging the $\theta$-root line with the Cartan subalgebra. Another four come from
the pairs of positive roots summing to $\theta$ identified in Subsection~\ref{subsec:D4}. A positive
and a negative root cannot sum to the highest root. Theorem~\ref{thm:single-core-second} therefore
gives $1+8=9$ for the coefficient of $q^2$ in the original polynomial. The compressed polynomial has
linear coefficient $8$, as in Example~\ref{ex:D4}.

\section{Limits as arrow multiplicities grow}\label{sec:limits}
Fix a nonzero dimension vector $d$ and write $\Omega$ for the arrow set of $Q$. For a family
$\boldsymbol n=(n_a)_{a\in\Omega}$ of positive integers, replace each arrow $a$ by $n_a$ parallel
copies to obtain $Q_{\boldsymbol n}$. By Theorem~\ref{thm:main}, the normalized polynomial
$F_{\boldsymbol n}(q)=q^{-\nu_{Q_{\boldsymbol n}}(d)}A_{Q_{\boldsymbol n},d}(q)$ belongs to $\N[q]$.

Hennecart proved convergence as any subset of multiplicities tends to infinity for loopless
quivers, and as all multiplicities grow in fixed positive ratios for arbitrary quivers. He also
gave a linear bound on the rate \cite[Theorem~3.2 and Proposition~3.9]{Hennecart}. Zveryk studies
stabilization from the leading degree when the quiver is fixed and the dimension vector varies
along suitable root strings \cite[Theorem~4.3]{Zveryk}. We allow the multiplicities of loops and
other arrows to grow independently. With $I$ and $J$ the vertices in $\supp d$ with and without
loops, respectively, define
\[ C_Q(d)=\sum_{j\in J}\binom{d_j}{2}+\sum_{i\in I}\binom{d_i-1}{2}. \]

\begin{theorem}\label{thm:limits}
Fix a nonempty subset $S\subseteq\Omega$ and the multiplicities outside $S$. As $n_a\to\infty$ for every
$a\in S$, the polynomials $F_{\boldsymbol n}$ converge coefficientwise to a series
$F_{S,\infty}\in\N[[q]]$. This series is the expansion at zero of a rational function whose finite poles
are roots of unity. If $\varepsilon_a=2$ for a loop and $\varepsilon_a=1$ for any other arrow, then
\[ \val\bigl(F_{\boldsymbol n}-F_{S,\infty}\bigr)\ \ge\ \min_{a\in S}(\varepsilon_a n_a)-C_Q(d). \]
In particular, taking $S=\Omega$ proves \cite[Conjecture~3.5]{Hennecart}.
\end{theorem}
\begin{proof}
We use Hennecart's expansion \cite[Theorem~3.3]{Hennecart}. In Hua's formula \eqref{eq:Hua}, let $r$
index the Adams operation and $t$ the factors of a term in the ordinary logarithm. The partitions
$\lambda_v^{(t)}$ satisfy $r\sum_t|\lambda_v^{(t)}|=d_v$, so only finitely many terms occur. For an
arrow $a:u\to v$ the coefficient of $n_a$ in the exponent of $q$ is
$r\sum_t\langle\lambda_u^{(t)},\lambda_v^{(t)}\rangle$. Normalization subtracts $d_v$ from this
coefficient if $a$ is a loop at $v$. The resulting coefficient for a loop is even and
nonnegative, since $\langle\lambda,\lambda\rangle-|\lambda|=\sum_{k\ge1}\lambda'_k(\lambda'_k-1)$.
Grouping terms with the same coefficients gives a finite set $\mathcal B\subset\N^\Omega$ and
rational functions $R_\beta(q)$ with
\begin{equation}\label{eq:expform}
 F_{\boldsymbol n}(q)=\sum_{\beta\in\mathcal B}q^{\sum_{a\in\Omega}\beta_a n_a}R_\beta(q).
\end{equation}
Every positive $\beta_a$ is at least $\varepsilon_a$.

To bound the valuations of $R_\beta$, let $D_v(q)=\prod_t a_{\lambda_v^{(t)}}(q^r)$ be the
denominator at $v$ before grouping. For any prime $p$, \eqref{eq:aut} identifies $\val D_v$ with
the exponent of $p$ in $D_v(p)$. The product of these automorphism groups embeds in
$\mathrm{GL}_{d_v}(\F_p)$ by restriction of scalars from $\F_{p^r}$. Hence
$\val D_v\le\binom{d_v}{2}$. Normalization adds $\sum_{i\in I}(d_i-1)$ to the exponent of $q$,
independently of
$\boldsymbol n$. Together these give $\val R_\beta\ge-C_Q(d)$. By \eqref{eq:aut}, any nonzero
finite pole of $R_\beta$ is a root of unity.

Let $F_{S,\infty}$ be the sum in \eqref{eq:expform} over $\beta$ with $\beta_a=0$ for all $a\in S$.
Every remaining term has valuation at least $\min_{a\in S}(\varepsilon_a n_a)-C_Q(d)$, since some
$a\in S$ has $\beta_a\ge\varepsilon_a$. As this bound tends to infinity, each Laurent coefficient of
$F_{S,\infty}$ eventually equals that of $F_{\boldsymbol n}\in\N[q]$. It follows that $F_{S,\infty}$
is regular at zero and has nonnegative integral coefficients.
\end{proof}

The coefficients through degree $k$ stabilize once $\varepsilon_a n_a>k+C_Q(d)$ for every $a\in S$.
Extending by zero on additional arrows preserves absolute indecomposability, since it leaves the
endomorphism algebra unchanged over every field extension. Thus if one choice of multiplicities
gives a nonzero polynomial, Theorem~\ref{thm:main} gives a positive constant term in the limit.

The compressed dimension vector $\bar d$ is independent of $\boldsymbol n$. Define a loopless quiver
$P_S$ on $\supp d$ using the compressed edge multiplicities at every pair of distinct vertices,
except that a pair $u,v$ joined by an arrow of $S$ is assigned $\max(\bar d_u,\bar d_v)$ edges.
The orientation is arbitrary.

\begin{corollary}\label{cor:limitconstant}
For every nonempty $S$, the constant term of $F_{S,\infty}$ is the root multiplicity
$\dim\mathfrak g_{P_S}[\bar d]$. In particular, when all multiplicities grow, it equals
$\dim(L_H)_{\bar d}$, where $H$ is the underlying simple graph on $\supp d$ and $L_H$ is the
\emph{free partially commutative Lie algebra} over $\Q$ with one generator $x_v$ of degree
$\epsilon_v$ at each vertex and relations $[x_u,x_v]=0$ for nonadjacent vertices.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main}, $F_{\boldsymbol n}(0)$ is the multiplicity in degree $\bar d$ after
compression. As in Hennecart's argument \cite[\S3.4]{Hennecart}, a Serre relation at a pair joined
by $m$ edges cannot affect degree $\bar d$ once $m\ge\max(\bar d_u,\bar d_v)$, since its degree
at one end is $m+1$. This bound eventually holds for every pair joined by an arrow in $S$. All
other relations agree with those of $P_S$. For $S=\Omega$, only the commutations at nonadjacent
vertices can affect degree $\bar d$.
\end{proof}

Arunkumar, Kus, and Venkatesh relate the multigraded dimensions of $L_H$ to graph multicoloring
\cite[(3.4) and \S5]{ArunkumarKusVenkatesh}.

\begin{example}
Take two vertices of dimension two, joined by one arrow, and add a loop at the first vertex. When both
multiplicities tend to infinity, Hennecart's formula \cite[\S3.3.2]{Hennecart} gives
\[ F_{\Omega,\infty}(q)=\frac{1+q+2q^2}{(1-q)(1-q^2)^2}. \]
Here $L_H$ is free on $x_1,x_2$. Its component of degree $(1,2)$ is the line spanned by
$[x_2,[x_2,x_1]]$, in agreement with the constant term one.
\end{example}

\section*{Declaration of generative AI and AI-assisted technologies}
We mildly used ChatGPT pro 6.0 to explore proofs and literature, and do experiments.
We take full responsibility for the mathematical content.

\bibliographystyle{amsplain}

\end{document}